\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Quiet windows of logarithmic order three halves and a sharp local pole-count criterion},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\RR}{\mathbb R}
\newcommand{\ee}{\mathrm e}
\begin{document}
\begin{center}
{\Large\bfseries Quiet windows of logarithmic order three halves\\
and a sharp local pole-count criterion\par}
\medskip Robert Barritz\par
Prepared with substantive AI assistance\par
{\small Preprint $\cdot$ Version 1 $\cdot$ 28 November 2026}
\end{center}

\noindent\textbf{Abstract.}
For every $D>0$ we construct a single real exponential series with absolutely
summable coefficients and $N(T)=O(T\log T)$ poles that is strictly negative
on infinitely many intervals of length $D(\log(2+U))^{3/2}$ starting at $U$.
The supremum of the real parts is unattained. The same series satisfies a
unit-height pole count of order $(\log(2+T))^{3/2}$.
More generally, for $1<\alpha\le3/2$ a unit-height count of order
$(\log(2+T))^\alpha$ gives an exact criterion for a prescribed width
to detect exponentially large weighted positive mass on every sufficiently
late interval. The criterion is that the width divided by $(\log(2+U))^\alpha$
tend to infinity. The lower construction can use a subsequence of any
prescribed sequence of starting points. The optimal order under the global count alone remains open.

\smallskip\noindent\textbf{Assurance status.}
Both results are candidate theorems. Written proofs are given for all scales.
Lean checked 29 auxiliary lemmas. Neither main theorem has a Lean proof.
Two AI reviewers reconstructed successive drafts. The computations check finite
instances of interpolation and counting. No qualified human mathematical
reading is documented, and the proofs still require independent scrutiny.

\section{Two counts and a prescribed width}
Put $\ell(u)=\log(2+u)$, using natural logarithms. Fix $0<B<2$ and
$\theta<B$. We consider a real locally integrable function on $[0,\infty)$
with the expansion
\begin{equation}\label{exp}
 g(u)=\sum_{\rho\in S}a_\rho\ee^{\rho u}+O(\ee^{\theta u}),
 \qquad \sum_{\rho\in S}|a_\rho|<\infty \quad (u\to\infty).
\end{equation}
The exponents are distinct, finite in every bounded height range, and satisfy
$0\le\Re\rho\le B=\sup_{\rho\in S}\Re\rho$. Coefficients are nonzero,
respect conjugation together with $S$, and are positive at real exponents.
Write $N(T)=\#\{\rho\in S:0\le\Im\rho\le T\}$. To the right of $\theta$
these exponents are simple poles of the Laplace transform: termwise
integration first holds to the right of $B$, and the resulting partial
fractions converge normally off their poles on compact sets. The remainder
has a holomorphic transform for $\Re s>\theta$.

\begin{theorem}[The three-halves obstruction]\label{obstruct}
For every $D>0$ and every sequence tending to infinity, some $g$ as in
\eqref{exp}, with zero remainder and unattained $B$, is strictly negative
on $[U,U+D\ell(U)^{3/2}]$ for a subsequence of those starts.
Its actual poles simultaneously satisfy
\[
 N(T)\ll (1+T)\ell(T),\qquad N(t+1)-N(t)\ll \ell(t)^{3/2}\quad(t,T\ge0).
\]
\end{theorem}

A single relative band can already produce logarithmic quiet windows.
Here each time interval uses many dyadic frequency bands. Interpolation
turns small Fourier values at the nodes into small values across each band;
a single logarithmic integral bounds the total such loss. The resulting
sign margin must still dominate earlier terms when the finite polynomials
are assembled into one series.

Define $J_\theta(g;U,h)=\int_U^{U+h}\ee^{-\theta u}\max(g(u),0)\,du$.
For a fixed $\alpha$, let $\mathcal C_\alpha$ consist of expansions
\eqref{exp} satisfying $N(t+1)-N(t)\ll_g\ell(t)^\alpha$. Each expansion
may have its own counting constant.
\begin{theorem}[Sharp local-density classification]\label{main}
Fix $1<\alpha\le3/2$. Every $g\in\mathcal C_\alpha$ has constants
$C,d>0$ such that $J_\theta(g;U,C\ell(U)^\alpha)\ge\ee^{dU}$ for all
sufficiently large $U$. For every positive finite width function $H$,
the following are equivalent:
\begin{enumerate}
\item For every $g\in\mathcal C_\alpha$ there are $d>0$ and $U_0$ such
that $J_\theta(g;U,H(U))\ge\ee^{dU}$ for all $U\ge U_0$.
\item $H(U)/\ell(U)^\alpha\to\infty$.
\end{enumerate}
The equivalence also holds if the class is restricted by
$N(T)\ll_g(1+T)\ell(T)$. All detection constants may depend on the fixed
expansion, $\theta$ and $\alpha$.
\end{theorem}

The first assertion supplies a series-dependent multiple. The equivalence
asks which \emph{one prescribed width} works across the whole class. Its
necessity will follow by constructing a series after fixing a subsequence
on which the multiple stays bounded. For detection we color the ordinates
so that each color is separated. A positive density cancels each color
while retaining part of the selected term. Two-point measures remove the
remaining low pairs, and repeated averaging damps the tail above height $U$.
The restrictions on $\alpha$ enter the lower construction.

\paragraph{Comparison.} Kozma and Oravecz bound zero-free intervals for
finite integer spectra and solve the case of a consecutive band
\cite[Theorems 1--2]{ko}. Kadlec constructs an infinite block series with
unattained supremum for any prescribed $o(U)$ width without a counting
hypothesis. His sparse-carrier variant admits a global $T\log T$
count through logarithmic widths \cite[Proposition 4.2 and the discussion
before Theorem 4.3]{kadlec}. His Corollary 4.4 bounds intervals of constant
sign for finite multiband trigonometric polynomials. Our lower bound uses
many bands \emph{within each block}, with a quantitative sign margin after
coefficient normalization. Under the global count alone, the provisional
upper bound in \cite[Theorem 1]{six} is of order $\ell(U)^2/\log\ell(U)$.
For one prescribed width $H$ to detect every series under the global
count alone, Theorem~\ref{obstruct} requires $H/\ell^{3/2}\to\infty$:
a bounded-ratio subsequence supplies the starts for a counterexample.
Here the scales are evaluated at $U$. By \cite[Theorem 1]{six},
$H/(\ell^2/\log\ell)\to\infty$ suffices. Whether the necessary condition
suffices remains open. By Theorem~\ref{main}, a counterexample to its
sufficiency would have to violate the unit-height bound of order
$\ell^{3/2}$. The construction also leaves open detection at a
series-dependent multiple of $\ell^{3/2}$ under the global count alone.
Our coefficients are freely chosen. Kadlec's question for zeta
\cite[\S6.3(ii)]{kadlec} imposes arithmetic structure.

\section{A multiband polynomial with a sign margin}
Fix $A\ge1$, $K=128A$, and a large even integer $J$. Put $h=AJ^\alpha$.
For $J/2\le j\le J$ set
\[
 X_j=2^j,\quad m_j=\lceil K j X_j\rceil,\quad w_j=m_j/(64h).
\]
Place $m_j$ equally spaced positive nodes, endpoints included, in
$I_j=[X_j,X_j+w_j]$. Write $\Gamma$ for the union and $M=\sum m_j$.
Uniformly in $j$, $w_j/X_j\le 2J^{1-\alpha}+1/(64hX_j)$, so eventually each
$I_j\subset[X_j,3X_j/2]$ and adjacent bands are separated by more than one.

\paragraph{The cost of small values on many bands.}
For any probability $\mu$ on $[0,h]$, let $F(z)=\int\ee^{izt}\,d\mu(t)$.
On the upper half-plane $|F|\le1$, and $F(i)\ge\ee^{-h}$. Therefore
\begin{equation}\label{budget}
 \int_{\RR}\frac{-\log|F(x)|}{\pi(1+x^2)}\,dx\le h .
\end{equation}
Indeed map the disk to the upper half-plane taking $0$ to $i$. The
submean inequality for $\log|F|$ bounds the means of $-\log|F|$ on
concentric circles by $-\log F(i)$. Fatou's lemma and the boundary
measure $dx/(\pi(1+x^2))$ give \eqref{budget}, including boundary zeros.

Suppose all node moduli are at most $\ee^{-10M}$. On $I_j$ write $m=m_j$,
$w=w_j$. The sum of absolute Lagrange basis values is bounded by
$(m-1)^{m-1}2^{m-1}/(m-1)!\le(2\ee)^{m-1}$: at node index $k$
the denominator has modulus $(w/(m-1))^{m-1}k!(m-1-k)!$, and every
numerator factor has modulus at most $w$. Since $|F^{(m)}(x)|\le h^m$,
real interpolation applied to the real and imaginary parts bounds the
error by $2(hw)^m/m!\le 2(\ee/64)^m$. Since $M\ge m$, this gives
$|F|\le (2\ee)^{m-1}\ee^{-10M}+2(\ee/64)^m\le\ee^{-m}$ for $m\ge2$.
The disjoint bands alone contribute to \eqref{budget} at least
\begin{equation}\label{loss}
 \sum_j\frac{m_jw_j}{16X_j^2}
 \ \ge\ \frac{K^2J^3}{8192h}\ \ge\ 2h .
\end{equation}
Here $\pi(1+x^2)\le16X_j^2$, $\sum j^2\ge J^3/8$, and
$h^2=A^2J^{2\alpha}\le A^2J^3$. This contradicts \eqref{budget},
including at $\alpha=3/2$. This is the crux: the bands contribute on the
scale $J^3/h$ against a budget of $h$. The comparison of $h^2$ with $J^3$
is the only step requiring $\alpha\le3/2$.

\paragraph{Preserving the margin after normalization.}
Let $V(t)=(\cos\gamma t,\sin\gamma t)_{\gamma\in\Gamma}$.
Every point in the compact convex hull of $V([0,h])$ is a probability
average, with at least one coordinate pair of modulus exceeding
$\ee^{-10M}$. For the point $p$ nearest zero the projection inequality
gives $\langle p/\norm p,V(t)\rangle\ge\norm p$ throughout $[0,h]$.
The real coefficient vector has Euclidean norm one. Dividing by $\sqrt{2M}$
gives a real polynomial $P$ supported on $\pm\Gamma$ with
\begin{equation}\label{margin}
 \sum_{\gamma\in\pm\Gamma} |\widehat P(\gamma)|\le1,\qquad
 P(t)\ge\ee^{-10M}/\sqrt{2M}\ge\ee^{-12M}\quad(0\le t\le h).
\end{equation}
Passing a cosine-sine pair to its two complex coefficients costs their
Euclidean pair norm, at most their real $\ell^1$ norm. In particular
$|P|\le1$ on the whole real line.

\section{One series on infinitely many windows}
Given $D>0$, take $J$ to be the largest even integer at most
$\tfrac12\log_2 U$. Fix $A$ so $h=AJ^\alpha\ge D\ell(U)^\alpha$ for
large $U$; this is possible since $J/\ell(U)\to1/(2\log 2)$.
Then $M=O_K(J2^J)=O_K(\sqrt U\log U)=o(U)$. The sublinear loss in
\eqref{margin} is what permits the following selection of starts.

Fix $\max(0,\theta)<\beta_0<\beta_1<\cdots\uparrow B$. Set $E_0=0$.
At stage $n$ fix $d_n=2^{-n}\exp[-B(E_{n-1}+1)]$. Choose the next start
$U_n$ along the prescribed sequence, beyond $E_{n-1}$ and sufficiently
large that the new dyadic range starts at least two indices above the
previous last index. With $J_n,h_n,M_n,P_n$ constructed at $U_n$, require
\[
 d_n\ee^{-12M_n}\ee^{(\beta_n-\beta_{n-1})U_n}\ge3.
\]
The real-part increment and $d_n$ are fixed before this choice, while
$M_n/U_n\to0$ along candidate starts. Put $E_n=U_n+h_n$ and define
\[
 g(u)=-\sum_{n\ge1}d_n\ee^{\beta_nu}P_n(u-U_n).
\]
Translation changes only coefficient phases. Total coefficient mass is
at most $\sum d_n\le1$, so the series converges absolutely, locally
uniformly in $u$, with zero remainder. On $[U_n,E_n]$ earlier terms (an empty sum for $n=1$)
have combined modulus at most $\ee^{\beta_{n-1}u}$; the current term is at
most $-3\ee^{\beta_{n-1}u}$. For $k>n$ we have $u\le E_{k-1}$,
so the $k$th future term has modulus at most $2^{-k}$. Their sum cannot
change the sign, even at the endpoints.

\paragraph{Both counts on the assembled spectrum.}
Across the entire series, octave $[2^j,2^{j+1})$ contributes at most
$\lceil Kj2^j\rceil$ positive ordinates. Summing up to
$j=\lfloor\log_2 T\rfloor$ bounds even partial last bands by
$O_K((1+T)\ell(T))$. Within a band the spacing is
$w_j/(m_j-1)>1/(64h_n)$. Any unit interval meeting it therefore contains
at most $1+64h_n$ nodes and meets no other band. If $[t,t+1]$ meets this band, then $2^j-1\le t\le 3\cdot2^j/2$, so
$\ell(t)\asymp j$ and $j\ge J_n/2$, giving the required $O(\ell(t)^\alpha)$
bound with a constant depending only on $A,\alpha$ at every stage. Dropping nodes with zero coefficients only reduces the counts.
Each block retains some coefficient by \eqref{margin}; distinct $\beta_n$ prevent cancellation between blocks. Thus the actual simple poles approach
$B$ without attaining it. This proves Theorem~\ref{obstruct} and the lower
construction at every exponent in Theorem~\ref{main}.

\section{Detection from the unit-height count}
Choose $\theta<\sigma<B$ and select a real exponent above $\sigma$ if
available. Otherwise choose a conjugate pair above $\sigma$ with least
positive ordinate, which exists by local finiteness. Write the selected
term as $\beta_*+i\omega$, $\omega\ge0$. Normalize by $\ee^{-\beta_*u}$.
Keep all real exponents above $\sigma$; call the other nonreal pairs above
$\sigma$, apart from the selected pair, unwanted. Their tilts
$b=\Re\rho-\beta_*$ have $|b|\le B<2$.

\paragraph{A positive filter for a separated list.}
Fix $h_0>0$ with $\omega h_0\le1$ and choose a nonnegative smooth
probability density $v$ compactly supported in $(0,h_0)$. Set
$F_b(x)=\int v(t)\ee^{bt+ixt}\,dt$. Two integrations by parts give
$|F_b(x)|\le C_{h_0}/(1+x^2)$ uniformly in $|b|\le2$ for this fixed bump;
$F_b(0)\ge\ee^{-2h_0}$. Suppose a finite symmetric list of frequencies
is $S_0$-separated from zero and from one another, with $b_{-\gamma}=b_\gamma$.
Set
\[
 G_{\gamma\nu}=F_{b_\gamma}(\gamma-\nu),\qquad v_\gamma=F_{b_\gamma}(\gamma).
\]
Each off-diagonal column sum and $\sum_\gamma|v_\gamma|$ are at most
$2C_{h_0}\sum_{k\ge1}(1+k^2S_0^2)^{-1}$, by spacing on either side
of a column frequency or zero. Choose $S_0$ so this is at most
$\ee^{-2h_0}/4$. Write $G=D+E$ with $D$ diagonal. In the maximum column-sum norm,
the diagonal lower bound gives
\[
 \|D^{-1}E\|_1\le 1/4,\qquad \|D^{-1}v_{\bullet}\|_1\le 1/4.
\]
Thus $(I+D^{-1}E)c=-D^{-1}v_{\bullet}$ has a unique solution with
$\|c\|_1\le (1-1/4)^{-1}/4=1/3$. Reflection and conjugation
preserve the system, so uniqueness gives $c_{-\nu}=\overline{c_\nu}$.
The density $v(t)(1+\sum_\nu c_\nu\ee^{-i\nu t})$ is real and at least
$2v(t)/3$. Normalizing it produces a probability on $[0,h_0]$ whose
integrals against $\ee^{(b_\gamma+i\gamma)t}$ all vanish.

\paragraph{Cost and survival.}
Take $T=U$ and group unwanted positive ordinates in $[2S_0,T]$
by assigning colors in increasing order, avoiding colors used within
distance $S_0$, including ties. An interval of this fixed length meets
$O_{g,S_0}(\ell(U)^\alpha)$ points by the unit-height count. The number of colors is at most one plus the maximum number of earlier conflicts. Reflect each color and convolve the
preceding probabilities, one per color. A single color retains modulus
at least $\cos(\omega h_0/2)$ at the selected frequency: project the phase
arc onto its midpoint direction. Thus the support cost and the negative
logarithm of the surviving modulus are both $O_{g,\theta}(\ell(U)^\alpha)$.

For each of the finitely many unwanted pairs below $2S_0$, convolve with
masses proportional to $1,\ee^{-b\pi/\gamma}$ at $0,\pi/\gamma$.
These kill the pair. For $\omega=0$ the selected multiplier is one.
For $\omega>0$, vanishing there would require equal masses and
$\omega/\gamma$ an odd integer. Equal masses force $b=0$, and minimality gives
$\gamma\ge\omega$, so the odd integer must be one. Both the real part
and the ordinate would then equal those of the selected exponent. The fixed product of these
moduli is positive. Denote the resulting support length by $W$.

\paragraph{Tail and forward shift.}
For fixed $\epsilon>0$, append $m=\lceil(B-\beta_*+\epsilon)U/\log2\rceil$
uniform probabilities on $[0,8/U]$. They add bounded length and give
the final measure $\mu$ a density at most $U/8$. For $\gamma>U$ the
normalized exponential integral of one such probability has modulus at most
$(1+\exp(8(B-\beta_*)/U))/8<1/2$ eventually, by integrating the
exponential explicitly. At $\omega$ the modulus is $1-O_\omega(U^{-2})$,
so the product of the $m$ selected moduli tends to one. The preceding
measure has multiplier at most $\exp(\max(b,0)W)$ at $b+i\gamma$.
Consequently, at a translate $t=U+O_{g,\theta}(1)$, the normalized
tail above height $U$ has modulus
\[
 \ll_g \exp((B-\beta_*)(t+W))\,2^{-m}
 \le \exp(-\epsilon U+O_{g,\theta}(W+1)).
\]
Absolute summability justifies termwise integration on each compact
interval. Terms of real part at most $\sigma$ and the remainder contribute
$O(\ee^{-(\beta_*-\sigma)U}+\ee^{-(\beta_*-\theta)U})$ on forward
shifts. Writing $A_U$ for the selected amplitude and $R_U$ for the combined
tail, low-real-part and remainder errors, the estimates give, for positive
constants fixed with the expansion and parameters,
\[
 A_U\ge c_1 e^{-c_2\ell(U)^\alpha},\qquad
 |R_U|\le c_3 e^{-c_4 U+c_5\ell(U)^\alpha}=o(A_U).
\]

For real selection use $t=U$: remaining real terms above $\sigma$ have
positive coefficients and positive multipliers. For a pair, choose $t$
in the first period after $U$ to align its phase. Thus the average of
$\ee^{-\beta_*u}g_+(u)$ at $u=t+s$, $d\mu(s)$, is at least
$\exp(-O_{g,\theta}(\ell(U)^\alpha))$. Choose $C$ so the translated
support lies in $[U,U+C\ell(U)^\alpha]$. For $u=t+s$ in this interval, the density bound gives
\[
 \int e^{-\beta_*u}g_+(u)\,d\mu(s)
 \le (U/8)e^{-(\beta_*-\theta)U}J_\theta(g;U,C\ell(U)^\alpha).
\]
Consequently
\[
 J_\theta(g;U,C\ell(U)^\alpha)
 \ \ge\ (8/U)\exp\big((\beta_*-\theta)U-O_{g,\theta}(\ell(U)^\alpha)\big).
\]
This exceeds $\ee^{dU}$ eventually for any fixed $0<d<\beta_*-\theta$.
Only the local count entered this argument. If $H(U)/\ell(U)^\alpha$
tends to infinity, the prescribed interval eventually contains this
series-dependent interval. If the ratio fails to diverge, choose $D>0$
and starts tending to infinity on which the ratio is at most $D$.
Section 3 gives one series with both counts and zero positive mass on a
subsequence. This proves both equivalences in Theorem~\ref{main}.

\section*{Scope, further extensions, and assurance}
The local-density criterion covers $1<\alpha\le3/2$. The optimal global-count window remains open.

\paragraph{Research standard and verification.}
Under the author's \emph{AI Assisted Mathematical Research Public Release
Standard} (AIM-R v2.6, editorial edition 2 \cite{aimr}), Theorems 1 and 2
have candidate theorem status. The author approved an exception to full Lean coverage for this edition.

\paragraph{AI assistance and human assessment.} Codex developed the proofs. Claude suggested
the original investigation, Claude Opus 5.5 reviewed Revision~1, and GPT-6 Astra Pro reviewed the subsequent draft. The exposition
follows \cite{read}. No qualified human mathematical reading is documented.

\paragraph{Tools, support and reuse.} For the Python checks see
\path{verification/report.pdf} inside \path{local-pole-density-v1-support.zip}.
Original material is dedicated under CC0 1.0 Universal.
Corrections: \url{https://tally.so/r/XxVr7O}.

\end{document}